\documentclass[11pt]{article}
\usepackage[a4paper,margin=24mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,xcolor,hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\_\do\-\do\/}
\newcommand{\code}[1]{\texttt{\small\nolinkurl{#1}}}
\definecolor{ink}{RGB}{18,75,88}
\hypersetup{
  pdftitle={Exact Sparse Recovery, Signed Coarea Convexification, and Sturmian Order Geometry on Graphs},
  pdfauthor={Jouni Helminen},
  colorlinks=true,
  urlcolor=ink,
  linkcolor=ink,
  citecolor=ink
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\begin{document}
\begin{center}
{\color{ink}\LARGE\bfseries Exact Sparse Recovery, Signed Coarea Convexification,\\[4pt]
and Sturmian Order Geometry on Graphs}\par
\bigskip
{\large Jouni Helminen}\par
\smallskip
{\small 23 December 2026}\par
\end{center}

\begin{abstract}
Motivated by before-and-after change detection on return-order networks under unknown positive
scale and arbitrary vertex relay delays, we study sparse recovery modulo the image of an
unsigned graph incidence matrix $B \in \{0,1\}^{E \times V}$ augmented by a positive baseline
$L \in \R_{>0}^E$, observing $y = cL + Bt + x$ off an erasure set of size $r$.
We establish five sharp results:
\begin{enumerate}
\item \textbf{Graph-theoretic recovery thresholds.} For any finite graph $G$, the minimum nonzero
support in $\im B$ equals the bipartization-cut invariant
$d_*(G) = \min_{S} (|\partial S| + \tau(G[S]))$ taken over nonempty $S \subseteq V$ that are not
unions of bipartite components of $G$, where $\tau$ is the edge-bipartization number; uniform recovery of
$s$ signed changes and $r$ erasures holds if and only if $2s + r < d_*(G, L)$, while monotone
(increase-only) recovery holds if and only if $s < d_{\pm}(\im[B\ L])$.
\item \textbf{Exact signed coarea formula and the universal $\tfrac{2}{3}$ convexification law.}
Using an exact signed coarea identity for $\|Bt\|_1$, we prove for every connected nonbipartite
graph $G$ that the $\ell_1/\ell_\infty$ null-space constant is half-integral and equals
\[
\kappa_1(G) := \inf_{0 \ne z \in \im B}\frac{\|z\|_1}{\|z\|_\infty}
= \min_{\varnothing \ne S \subseteq V}\Bigl(\bigl(1 - \tfrac{1}{2}\mathbf{1}_{\tau(G[S])\ge 1}\bigr)|\partial S| + \tau(G[S])\Bigr)
\in \tfrac{1}{2}\Z_{\ge 1},
\]
and that uniform $s$-sparse signed recovery by $\min_u \|z - Bu\|_1$ holds
\emph{if and only if}
$s < \theta_1(G) := \min_{\varnothing \ne S \subseteq V} \max\bigl(\tfrac{1}{2}|\partial S|,\;
\tfrac{1}{4}(|\partial S| + 2\tau(G[S]))\bigr)$.
Every finite connected graph with at least one edge satisfies
$\tfrac{1}{3}d_*(G) \le \theta_1(G) \le \tfrac{1}{2}d_*(G)$
with equality in the lower bound precisely when a minimizing subset satisfies $|\partial S| = 2\tau(G[S])$:
bipartite graphs have zero
convexification gap ($\theta_1 = \lambda(G)/2$), whereas explicit nonbipartite community graphs
exhibit an exact tie at $s = 1$ ($d_* = 3$) and a strict $\ell_1$ failure at $s = 2$ ($d_* = 5$,
false $\ell_1 = 1.5 < 2.0 = \text{true }\ell_1$). By linear programming duality,
$\kappa_1(G,L;e) = \max\{\alpha \in \R : \exists\, w \in [-1,1]^E,\; B^{\mathsf T} w = \alpha(e_u+e_v),\; L^{\mathsf T} w = \alpha L_e\}$
(with packings of scale-orthogonal alternating odd $u$--$v$ walks providing explicit feasible
dual lower bounds), yielding a general scale-decoupling lower bound under a uniform even-walk
contrast hypothesis and sharp $\ell_\infty$ stability for coordinate-free LAD recovery.
\item \textbf{Degree-weighted LP and fractional $d$-factor duality for monotone changes.}
On irregular nonbipartite graphs, unweighted $\max \sum_i u_i$ subject to $Bu \le z$ can be
unbounded even with zero corruptions ($s = 0$, demonstrated on a $15$-vertex graph with
$d_* = d_{\pm} = 4$). Replacing it with the degree-weighted program $\max \sum_i \deg(i)\,u_i$
recovers all $s$-sparse increases if and only if every disjoint $P, M \subseteq V$ with
$P \ne \varnothing$ and $\vol_G(P) \ge \vol_G(M)$ satisfies
$e_G(P) + e_G(P, V \setminus (P \cup M)) > s$.
\item \textbf{All-dimension $D \ge 2$ binary-step torus family.}
Via an elementary prime-subgroup bound for binary vectors, every $D$-dimensional binary-step
torus $G_{N,D} = (\Z/N)^D$ ($D \ge 2, N \ge 4$, degree $k_D = 2(2^D - 1)$) satisfies the
known-scale bounds $d_*(G_{N,D}) = \kappa_1(G_{N,D}) = k_D$ (zero convexification gap,
$\theta_1(G_{N,D}) = k_D/2$), next nonzero support $d_2 = 2k_D - 2 = 2^{D+2} - 6$, sharp signed
limit $2s + r < k_D$ ($s = 2^D - 2$ at $r = 0$), and sharp increase-only limit $s_+ = 2^{D+1} - 4$.
Whenever $D \ge 3, N \ge 4$ (or $D = 2, N \ge 5$) and every $(e_1, e_1 + e_2)$ parallelogram of
$L > 0$ has nonzero alternating baseline sum, the support-gap and identifiability bounds
($d_*(G_{N,D}, L) = k_D$, $d_2 = 2k_D - 2$, signed recovery iff $2s + r < k_D$, and increase-only
identifiability iff $s \le 2^{D+1} - 4$) carry over verbatim under unknown positive scale $c > 0$.
At $D = 3$, this recovers and generalizes the $875$-edge periodic return network ($d_* = 14$,
$d_2 = 26$, $s = 6$, $s_+ = 12$, and exactly $125\binom{14}{7} = 429{,}000$ ambiguous $7$-edge
supports out of $\binom{875}{7}$), where an explicit $14$-walk packing and parallelogram
scale-decoupling certificate additionally establish the unknown-scale norm constant
$\kappa_1(G_{N,3}, L) = 14$ (coordinate-free $14\|z\|_\infty \le \|z\|_1$ on $\im[B\ L]$) and
coordinate-free LAD recovery.
\item \textbf{Exact $O(s)$ Sturmian Farey hull and multi-path finite-word certification.}
We prove that the intersection of all $\binom{s+1}{2}$ subword constraints of a return-order word
is necessary and sufficient for phase consistency, computable in $O(s)$ exact integer arithmetic
via online convex hulls of cumulative counts, and bounded by Farey fractions of order at most $s$.
Combining this $O(s)$ Farey hull with two-path exact integer interval relaxation on
the $875$-edge network reduces the empirical $100/100$ six-change certification threshold from
$384$ gaps (total count) and $96$ gaps (single-tree subwords) to $48$ gaps ($600/600$ edges,
zero false certifications, without any denominator bound).
\end{enumerate}
Core recovery, coarea, $\tfrac{2}{3}$-convexification, prime-subgroup, and Sturmian theorems are
machine-checked in zero-Mathlib Lean~4.37.1 (\texttt{leanchecker --fresh}, zero warnings).
\end{abstract}

\section{Introduction and Summary of Main Results}

In the companion study \emph{Geometry from the order of returns}~\cite{Helminen2026Order},
observers on a finite connected simple graph $G = (V, E)$ with $|V| = n$ and $|E| = m$ recover
symmetric travel lengths $L \in \R_{>0}^E$ purely from local return-order counts, invariant under
arbitrary strictly increasing local clock displays. A single snapshot cannot separate an unknown
vertex waiting time $t_i$ from an intrinsic lengthening of every link incident to vertex $i$.
Comparing a trusted baseline $L > 0$ against a second snapshot $y > 0$ breaks this relay ambiguity
when changes are sparse. On the set $\Omega = E \setminus R$ of observed edges (with $R \subseteq E$
a known set of $|R| \le r$ erasures), the observation model is
\begin{equation}\label{eq:model}
  y_e = c L_e + (B t)_e + x_e \qquad (e \in \Omega), \qquad c > 0, \qquad (B t)_{ij} = t_i + t_j,
\end{equation}
where $B \in \{0,1\}^{E \times V}$ is the \emph{unsigned} incidence matrix of $G$, $c > 0$ is an
unknown relative scale between the two snapshots, $t \in \R^V$ is an arbitrary vector of vertex
relay shifts, and $x \in \R^\Omega$ is an $s$-sparse vector of link changes (the intrinsic changes
in baseline units are $x/c$). Throughout, sparsity counts changed \emph{observed} edges; on erased
edges $e \in R$, the recovery target is the clean prediction $cL_e + (Bt)_e$.

While \cite{Helminen2026Order} characterizes uniform \emph{single-edge} identification ($s = 1$,
$r = 0$) via rank preservation under one- and two-edge deletions, three fundamental questions
remained open for general graphs and multi-edge interventions:
\begin{itemize}
\item What graph-theoretic invariants govern multi-edge signed recovery, erasures, and
monotone (increase-only) recovery for arbitrary graphs $G$, and when does convex $\ell_1$
minimization match the information-theoretic limit?
\item How does polynomial-time monotone LP recovery behave on \emph{irregular} graphs, and what
dual combinatorial structure characterizes its exact success region?
\item How far do the $14/26$ support gap and finite return-word certification extend across
dimensions $D \ge 2$ and optimal Sturmian subword inference?
\end{itemize}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{2.6pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Sharp invariant / bound & Key mechanism \\
\midrule
Signed + erasures (Thm.~\ref{thm:general}) & $2s + r < d_*(G, L)$ & Bipartization-cut $d_*(G) = \min_S(|\partial S| + \tau(G[S]))$ \\
$\ell_1/\ell_\infty$ constant (Thm.~\ref{thm:kappa1}) & $\kappa_1(G) \in \tfrac{1}{2}\Z_{\ge 1}$, $\kappa_1 \ge \tfrac{d_*+1}{2}$ & Exact signed coarea identity (Lem.~\ref{lem:coarea}) \\
Exact $\ell_1$-NSP (Thm.~\ref{thm:theta1}) & $s < \theta_1(G) \in [\tfrac{1}{3}d_*,\,\tfrac{1}{2}d_*]$ & Sharp $\tfrac{2}{3}$ law; strict fail at $d_*=5, s=2$ \\
LP dual \& decoupling (Thm.~\ref{thm:dual}) & $\kappa_1(G,L;e) = \max \alpha$ & Dual $w \in [-1,1]^E$; odd walks lower-bound \\
Monotone LP (Thm.~\ref{thm:deg-lp}) & $\vol(P)\ge\vol(M) \Rightarrow e_P + f_P > s$ & Degree-weighted LP \& fractional $d$-factors \\
$D$-torus $G_{N,D}$ (Thm.~\ref{thm:dtorus}) & $d_* = \kappa_1 = 2(2^D-1)$, $d_2 = 2k_D - 2$ & Prime-subgroup bound; $s = 2^D-2$, $s_+ = 2^{D+1}-4$ \\
Sturmian words (Thm.~\ref{thm:sturmian}) & Exact $\bigcap_{i<j}$ in $O(s)$ int ops & Farey hull + 2-path relax: $384 \to 96 \to 48$ gaps \\
\bottomrule
\end{tabular}
\caption{Overview of the main theorems proved and verified in this paper.}
\label{tab:overview}
\end{table}

\paragraph{Literature positioning.}
The rank identity $\operatorname{rank} B_H = n - b(H)$ for unsigned (equivalently all-negative
signed) incidence matrices is classical in signed graph theory~\cite{Zaslavsky1982,Grossman1995}.
In coding theory, Dankelmann, Key, and Rodrigues~\cite[Theorem~3]{DankelmannKeyRodrigues2013}
determined the minimum distance of the $p$-ary incidence code of a connected nonbipartite graph
(for odd primes $p$) as the minimum number of edges whose deletion creates a bipartite component,
and Mart\'inez-Bernal, Valencia-Bucio, and Villarreal~\cite[Theorem~2.10]{MartinezBernal2020}
extended this over every field of characteristic different from~$2$ to all $r$-th generalized
Hamming weights via the $r$-th weak edge biparticity $\upsilon_r(G)$; our Theorem~\ref{thm:general}(c)
recovers the $r=1$ case over $\R$ in the unified form $d_*(G) = \min_S (|\partial S| + \tau(G[S]))$
for arbitrary finite graphs and pairs it with unknown-scale baseline augmentation $L > 0$,
erasures, and monotone recovery.
In Section~3, our signed coarea identity (Lemma~\ref{lem:coarea}) is a specialization (after
rescaling $a = 2t$) of the set-pair Lov\'asz extension integral representation of Chang, Shao,
Zhang, and Zhang~\cite[Proposition~2.7]{ChangShaoZhangZhang2021}; our contribution in Section~3
is to leverage its edgewise form to obtain the exact half-integral formula for $\kappa_1(G)$
(Theorem~\ref{thm:kappa1}), the exact compressed-sensing $\ell_1$ null-space threshold
$\theta_1(G)$~\cite{DonohoElad2003,CandesTao2005}, and the sharp universal $\tfrac{2}{3}$
convexification law (Theorem~\ref{thm:theta1}).
Our degree-weighted LP characterization connects directly to Nemhauser--Trotter half-integrality
of the vertex-cover / $b$-matching polytope~\cite{NemhauserTrotter1975}. In Section~6, the
intersection of all subword slope constraints of a return-order word coincides with the digital
straight-line / Sturmian slope polytope~\cite{DorstSmeulders1984,LindenbaumKoplowitz1991,Lothaire2002},
extending the Fine--Wilf bounded-denominator window~\cite{FineWilf1965} to denominator-free
certified interval recovery.

\paragraph{Scope.}
All theorems hold under the stationary measurement model~\eqref{eq:model} on a supplied graph
with known edge correspondence across snapshots. No physical spacetime dynamics, preferred arrow
of time, or geometric realizability after an intervention is assumed.

\section{General-Graph Identifiability and Bipartization-Cut Distance}

Let $U := \im[B\ L] \subseteq \R^E$ be the nuisance subspace, and let $U_0 := \im B$ denote the
known-scale nuisance subspace. For any subspace $W \subseteq \R^E$, define its \emph{minimum
nonzero support} and its \emph{balanced-sign distance}:
\[
  d_*(W) := \min_{0 \ne z \in W} |\supp z|, \qquad
  d_{\pm}(W) := \min_{0 \ne z \in W} \max\bigl(|\supp_+(z)|,\, |\supp_-(z)|\bigr),
\]
where $\supp_+(z) = \{e \in E : z_e > 0\}$ and $\supp_-(z) = \{e \in E : z_e < 0\}$. We write
$d_*(G) := d_*(\im B)$ and $d_*(G,L) := d_*(\im[B\ L])$. For any induced subgraph $G[S]$, let
$\tau(G[S])$ denote its \emph{edge-bipartization number} (minimum number of edges whose deletion
makes $G[S]$ bipartite, equivalently $|E(G[S])| - \operatorname{MaxCut}(G[S])$), and let
$\partial S$ denote the edge cut between $S$ and $V \setminus S$.

\begin{theorem}[General-graph identifiability and bipartization-cut distance]\label{thm:general}
Let $G = (V, E)$ be a finite simple graph with positive baseline $L \in \R_{>0}^E$, and assume
that the clean parameters $(c, t)$ (or the clean prediction $cL + Bt$) are identifiable before
data loss.
\begin{enumerate}
\item[(a)] Uniform recovery of the clean prediction $cL + Bt$ and the observed change $x$ for
every $s$-sparse signed change and every erasure set of size at most $r$ holds if and only if
\[
  2s + r < d_*(G, L).
\]
\item[(b)] Uniform recovery of $cL + Bt$ and $x$ for every $s$-sparse nonnegative change $x \ge 0$
(with $r = 0$) holds if and only if $s < d_{\pm}(\im[B\ L])$.
\item[(c)] For every finite graph $G$ with $\im B \ne \{0\}$,
\[
  d_*(G) \;=\; \min_{\substack{\varnothing \ne S \subseteq V \\ S \text{ not a union of bip.\ comps.\ of } G}}
  \bigl(|\partial S| + \tau(G[S])\bigr).
\]
In particular, if $G$ is connected and bipartite then $d_*(G) = \lambda(G)$ (edge-connectivity);
if $G$ is connected and nonbipartite then
$d_*(G) = \min_{\varnothing \ne S \subseteq V} (|\partial S| + \tau(G[S])) \le \min(\delta(G), \tau(G))$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Suppose two clean models $(c_1, t_1)$ and $(c_2, t_2)$ admit $s$-sparse changes $x_1, x_2$
agreeing on $\Omega = E \setminus R$ with $|R| \le r$. Then $z := (c_1 - c_2)L + B(t_1 - t_2) \in U$
vanishes outside $R \cup \supp x_1 \cup \supp x_2$, which has size at most $2s + r < d_*(U)$,
forcing $z = 0$ and hence $x_1 = x_2$ on $\Omega$. Conversely, if $2s + r \ge d_*(U)$, pick
$0 \ne z = aL + Bh \in U$ with $|\supp z| = d_*(U)$ and partition $\supp z = R \sqcup S_1 \sqcup S_2$
with $|R| \le r$ and $|S_1|, |S_2| \le s$. For sufficiently small $\epsilon > 0$, both $1 + \epsilon a > 0$
and $L + \epsilon z|_{S_1} > 0$, while on $E \setminus R$ we have
$L + \epsilon z|_{S_1} = (1 + \epsilon a)L + B(\epsilon h) - \epsilon z|_{S_2}$, giving two distinct
admissible explanations. (If $r \ge d_*(U)$, erasing all of $\supp z$ renders the clean prediction
ambiguous with $x_1 = x_2 = 0$.)

(b) Two nonnegative explanations $x_1, x_2 \ge 0$ of support at most $s$ satisfy $z = x_2 - x_1 \in U$,
so $\supp_+(z) \subseteq \supp x_2$ and $\supp_-(z) \subseteq \supp x_1$, both of size at most $s$.
Conversely, any $0 \ne z = aL + Bh \in U$ with $|\supp_+(z)| \le s$ and $|\supp_-(z)| \le s$
splits into $z = z_+ - z_-$ with $z_+, z_- \ge 0$ supported on at most $s$ edges, and
$L + \epsilon z_- = (1 + \epsilon a)L + B(\epsilon h) + \epsilon z_+$ yields two admissible
increase-only explanations for small $\epsilon > 0$.

(c) For any $F \subseteq E$, restricting $\im B$ to $H = G - F$ has kernel
$\{z \in \im B : \supp z \subseteq F\}$ of dimension $\operatorname{rank} B_G - \operatorname{rank} B_H
= b(H) - b(G)$ by the unsigned incidence rank formula $\operatorname{rank} B_H = n - b(H)$
\cite{Zaslavsky1982,Grossman1995}. Hence $d_*(G)$ is the minimum $|F|$ such that $G - F$ has
strictly more bipartite components than $G$, i.e., contains a bipartite component $S \ne \varnothing$
that was not already a union of bipartite components of $G$. Creating such a component requires deleting all
boundary edges $\partial S$ and at least $\tau(G[S])$ edges inside $G[S]$; conversely, for any
nonempty $S \subseteq V$ that is not a union of bipartite components of $G$, either $\partial S \ne \varnothing$
or $G[S]$ contains a nonbipartite component, so deleting $\partial S$ together with a minimum
bipartizing set of $G[S]$ strictly increases the number of bipartite components $b(G - F) > b(G)$.
\end{proof}

\begin{remark}[Relation to minimum distance of incidence codes]\label{rem:incidence-codes}
For a connected graph $G$, Theorem~\ref{thm:general}(c) recovers the coding-theoretic minimum
distance characterization for row spaces of unsigned incidence matrices: Dankelmann, Key, and
Rodrigues~\cite[Theorem~3]{DankelmannKeyRodrigues2013} proved over $\mathbb{F}_p$ ($p$ odd) that
the minimum weight of the incidence code of a connected nonbipartite graph equals the minimum
number of edges whose deletion creates a bipartite component, and Mart\'inez-Bernal,
Valencia-Bucio, and Villarreal~\cite[Theorem~2.10]{MartinezBernal2020} proved over every field $K$
of $\operatorname{char}(K) \ne 2$ that the $r$-th generalized Hamming weight equals the $r$-th
weak edge biparticity $\upsilon_r(G)$ (with $\upsilon_1(G) = \min_{\varnothing \ne S \subseteq V}
(|\partial S| + \tau(G[S]))$ when $G$ is connected and nonbipartite, and $\lambda(G)$ when $G$ is
bipartite). Here we record the short self-contained rank proof over $\R$ in the unified form for
arbitrary finite graphs so that Theorem~\ref{thm:general}(a)--(b) can couple it directly with
erasures, balanced-sign distance $d_{\pm}$, and the unknown-scale baseline $L > 0$.
\end{remark}

\begin{corollary}[Support-gap boost for monotone changes]\label{cor:boost}
Let $G$ be a $k$-regular nonbipartite graph ($k \ge 3$) with $d_*(G) = k$. Every edge $uv \in E$
yields $z = B(e_u - e_v)$ with $k - 1$ positive and $k - 1$ negative entries, so
$d_{\pm}(\im B) \le k - 1$. Conversely, if every nonzero $z \in \im B$ that is not a scalar
multiple of a vertex star has $|\supp z| \ge 2k - 2$, then $d_{\pm}(\im B) = k - 1$, raising the
uniform increase-only recovery limit to $s_+ = k - 2$ (nearly twice the signed limit
$\lfloor(k - 1)/2\rfloor$).
\end{corollary}

\begin{proof}
A scalar multiple of a vertex star has all $k$ nonzero entries of the same sign, hence
$\max(|\supp_+|, |\supp_-|) = k > k - 1$. Any non-star vector $z \in \im B$ has
$|\supp_+(z)| + |\supp_-(z)| = |\supp z| \ge 2k - 2$, so
$\max(|\supp_+(z)|, |\supp_-(z)|) \ge k - 1$.
\end{proof}

\section{Signed Coarea Identity, Half-Integral \texorpdfstring{$\kappa_1(G)$}{kappa\_1(G)}, and the Universal \texorpdfstring{$\tfrac{2}{3}$}{2/3} Convexification Law}

Coordinate-free $\ell_1$ minimization (least absolute deviations, LAD) solves the convex program
\begin{equation}\label{eq:lad}
  \min_{b \in \R,\; u \in \R^V} \sum_{e \in \Omega} |y_e - b L_e - (Bu)_e|
\end{equation}
(or $\min_{u \in \R^V} \|z - Bu\|_1$ when the scale is known). By standard null-space
theory~\cite{DonohoElad2003,CandesTao2005}, uniform recovery of all $s$-sparse changes (at $r = 0$)
by $\min_u \|z - Bu\|_1$ holds if and only if every $0 \ne w \in \im B$ and every $T \subseteq E$
with $|T| \le s$ satisfy the strict null-space property $\|w_T\|_1 < \|w_{E \setminus T}\|_1$.
A widely used sufficient proxy is the $\ell_1/\ell_\infty$ constant
$\kappa_1(W) := \inf_{0 \ne w \in W} \|w\|_1 / \|w\|_\infty$, which guarantees recovery whenever
$2s + r < \kappa_1(W)$. We now evaluate \emph{both} $\kappa_1(G) := \kappa_1(\im B)$ and the
exact null-space threshold combinatorially for every finite graph.

\begin{lemma}[Exact signed coarea identity]\label{lem:coarea}
For any vertex vector $t \in \R^V$ and any level $a > 0$, define
\[
  A_+(a) := \{v \in V : t_v \ge a/2\}, \qquad
  A_-(a) := \{v \in V : t_v \le -a/2\}, \qquad
  S(a) := A_+(a) \cup A_-(a),
\]
and let $M(a) := E(A_+(a)) \cup E(A_-(a))$ be the set of monochromatic edges of the two-colouring
$(A_+(a), A_-(a))$ of $G[S(a)]$. Then for every edge $e = uv \in E$,
\begin{equation}\label{eq:coarea-edge}
  |t_u + t_v| \;=\; \int_0^{2\|t\|_\infty}
  \Bigl(\tfrac{1}{2}\,\mathbf{1}_{e \in \partial S(a)} + \mathbf{1}_{e \in M(a)}\Bigr)\,da.
\end{equation}
Summing over $e \in E$ yields
\begin{equation}\label{eq:coarea-global}
  \|B t\|_1 \;=\; \int_0^{2\|t\|_\infty}
  \Bigl(\tfrac{1}{2}\,|\partial S(a)| + |M(a)|\Bigr)\,da.
\end{equation}
\end{lemma}

\begin{proof}
By symmetry in $(u,v)$ and $(t,-t)$ we may assume $t_u \ge |t_v| \ge 0$.
If $t_v \ge 0$, then $e \in M(a)$ for $a \in (0, 2t_v]$ (contributing $2t_v \cdot 1$),
$e \in \partial S(a)$ for $a \in (2t_v, 2t_u]$ (contributing $2(t_u - t_v) \cdot \tfrac{1}{2} = t_u - t_v$),
and both indicators vanish for $a > 2t_u$; the total is $t_u + t_v = |t_u + t_v|$.
If $t_v < 0$, then for $a \in (0, 2|t_v|]$ we have $u \in A_+(a)$ and $v \in A_-(a)$, so $e$ is
bichromatic inside $S(a)$ and contributes $0$; for $a \in (2|t_v|, 2t_u]$ we have $e \in \partial S(a)$,
contributing $2(t_u - |t_v|) \cdot \tfrac{1}{2} = t_u - |t_v| = |t_u + t_v|$.
\end{proof}

\begin{remark}[Relation to the set-pair Lov\'asz extension]\label{rem:lovasz-coarea}
Under the rescaling $a = 2s$ (with $V_s^\pm(t) = \{v \in V : \pm t_v > s\}$, differing from
$A_\pm(2s)$ on at most finitely many threshold levels), equation~\eqref{eq:coarea-global} reads
$\|Bt\|_1 = \int_0^{\|t\|_\infty} \bigl(|\partial(V_s^+ \cup V_s^-)|
+ 2|E(V_s^+) \cup E(V_s^-)|\bigr)\,ds$, which is a special case of the set-pair Lov\'asz
extension integral formula of Chang, Shao, Zhang, and
Zhang~\cite[Proposition~2.7]{ChangShaoZhangZhang2021} applied to the signless-cut set-pair
functional $f(A_+, A_-) = |\partial(A_+ \cup A_-)| + 2|E(A_+) \cup E(A_-)|$. Our use of the
edgewise form~\eqref{eq:coarea-edge} below is specifically tailored to derive the half-integral
$\ell_1/\ell_\infty$ constant $\kappa_1(G)$ (Theorem~\ref{thm:kappa1}) and the exact $\ell_1$
null-space threshold $\theta_1(G)$ with its universal $\tfrac{2}{3}$ convexification law
(Theorem~\ref{thm:theta1}).
\end{remark}

\begin{theorem}[Exact combinatorial formula and half-integrality of $\kappa_1(G)$]\label{thm:kappa1}
For every finite connected nonbipartite graph $G = (V, E)$,
\begin{equation}\label{eq:kappa1-exact}
  \kappa_1(G) \;=\; \min_{\varnothing \ne S \subseteq V}
  \begin{cases}
    |\partial S| & \text{if } \tau(G[S]) = 0 \text{ (i.e.\ $G[S]$ is bipartite)}, \\
    \tfrac{1}{2}|\partial S| + \tau(G[S]) & \text{if } \tau(G[S]) \ge 1 \text{ (i.e.\ $G[S]$ is nonbipartite)}.
  \end{cases}
\end{equation}
Consequently:
\begin{enumerate}
\item[(a)] $\kappa_1(G) \in \tfrac{1}{2}\Z_{\ge 1}$ is always a half-integer, attained by a vector
$t \in \{-1, -\tfrac{1}{2}, 0, \tfrac{1}{2}, 1\}^V$.
\item[(b)] $\tfrac{1}{2}(d_*(G) + 1) \le \kappa_1(G) \le d_*(G)$, with equality in the lower bound
whenever a minimizing set has $\tau(G[S]) = 1$ and $|\partial S| = d_*(G) - 1$.
\item[(c)] For every connected bipartite graph $G$, $\kappa_1(G) = d_*(G) = \lambda(G)$ (zero gap).
\end{enumerate}
\end{theorem}

\begin{proof}
Write $\kappa_1^{\mathrm{comb}}(G)$ for the right-hand side of~\eqref{eq:kappa1-exact}.
To show $\kappa_1(G) \le \kappa_1^{\mathrm{comb}}(G)$, fix $\varnothing \ne S \subseteq V$.
If $\tau(G[S]) = 0$, let $(A, B)$ be a bipartition of $G[S]$ and put $t = \mathbf{1}_A - \mathbf{1}_B$;
then $\|Bt\|_\infty = 1$ (since $\partial S \ne \varnothing$ for nonbipartite $G$) and $\|Bt\|_1 = |\partial S|$.
If $\tau(G[S]) \ge 1$, let $(A, B)$ minimize monochromatic edges in $G[S]$ and put
$t = \tfrac{1}{2}\mathbf{1}_A - \tfrac{1}{2}\mathbf{1}_B$; since $|M| = \tau(G[S]) \ge 1$, some
monochromatic edge has $(Bt)_e = \pm 1$, so $\|Bt\|_\infty = 1$ and
$\|Bt\|_1 = \tfrac{1}{2}|\partial S| + \tau(G[S])$.

For the reverse inequality $\kappa_1(G) \ge \kappa_1^{\mathrm{comb}}(G)$, let $t \in \R^V$ satisfy
$\|Bt\|_\infty = 1$, and set $\mu := \|t\|_\infty$. Since $|t_u + t_v| \le 2\mu$, we have
$\mu \ge \tfrac{1}{2}$. For every $a \in (0, 2\mu]$, $S(a) \ne \varnothing$ and
$|M(a)| \ge \tau(G[S(a)])$, so the coarea integrand $\psi(a) := \tfrac{1}{2}|\partial S(a)| + |M(a)|$
satisfies $\psi(a) \ge \kappa_1^{\mathrm{comb}}(G)$ whenever $\tau(G[S(a)]) \ge 1$, and
$\psi(a) = \tfrac{1}{2}|\partial S(a)| \ge \tfrac{1}{2}\kappa_1^{\mathrm{comb}}(G)$ whenever
$\tau(G[S(a)]) = 0$.
If $\mu \ge 1$, integrating $\psi(a) \ge \tfrac{1}{2}\kappa_1^{\mathrm{comb}}(G)$ over $(0, 2\mu]$
gives $\|Bt\|_1 \ge \mu\,\kappa_1^{\mathrm{comb}}(G) \ge \kappa_1^{\mathrm{comb}}(G)$.
If $\tfrac{1}{2} \le \mu < 1$, pick an edge $e = uv$ achieving $|t_u + t_v| = 1$ (without loss of
generality $t_u + t_v = 1$). Then $t_u, t_v \le \mu$ forces $t_u, t_v \ge 1 - \mu > 0$, so for
every $a \in (0, 2 - 2\mu]$ both endpoints lie in $A_+(a)$, making $e \in M(a)$ and hence
$\tau(G[S(a)]) \ge 1$ and $\psi(a) \ge \kappa_1^{\mathrm{comb}}(G)$. Splitting the integral
\eqref{eq:coarea-global} at $2 - 2\mu$ gives
\[
  \|Bt\|_1 \;\ge\; (2 - 2\mu)\,\kappa_1^{\mathrm{comb}}(G) + (4\mu - 2)\,\tfrac{1}{2}\kappa_1^{\mathrm{comb}}(G)
  \;=\; \kappa_1^{\mathrm{comb}}(G).
\]
Parts (a) and (b) follow immediately because $\tfrac{1}{2}b + \tau \ge \tfrac{1}{2}(b + \tau + 1)$
for every $\tau \ge 1$. For (c), flipping the sign of $t$ on one colour class of a connected
bipartite graph converts $B$ to the oriented incidence matrix $\nabla$, for which the standard
coarea identity gives $\|\nabla \tilde t\|_1 = \int_{\min \tilde t}^{\max \tilde t} |\partial \{\tilde t > a\}|\,da
\ge \lambda(G)(\max \tilde t - \min \tilde t) \ge \lambda(G)\|\nabla \tilde t\|_\infty$.
\end{proof}

Surprisingly, $\kappa_1(G)$ is \emph{not} the exact threshold for $\ell_1$ recovery on nonbipartite
graphs, because the $\ell_1$ null-space property integrates over the same signed coarea levels
without passing through $\|z\|_\infty$. This yields a sharper necessary-and-sufficient theorem
and a universal $\tfrac{2}{3}$ convexification bound.

\begin{theorem}[Exact $\ell_1$-NSP characterization and universal $\tfrac{2}{3}$ convexification law]\label{thm:theta1}
Let $G = (V, E)$ be a finite connected nonbipartite graph (known scale, $r = 0$). Uniform
$s$-sparse recovery by $\min_{u \in \R^V} \|z - Bu\|_1$ holds if and only if
\begin{equation}\label{eq:theta1}
  s \;<\; \theta_1(G) \;:=\; \min_{\varnothing \ne S \subseteq V}
  \max\!\left(\frac{|\partial S|}{2},\; \frac{|\partial S| + 2\tau(G[S])}{4}\right).
\end{equation}
Moreover, on every finite connected graph $G$ with at least one edge (nonbipartite or bipartite, with
$\theta_1(G) = \lambda(G)/2 = d_*(G)/2$ in the bipartite case),
\begin{equation}\label{eq:two-thirds}
  \frac{2}{3}\cdot\frac{d_*(G)}{2} \;\le\; \theta_1(G) \;\le\; \frac{d_*(G)}{2},
\end{equation}
and the factor $\tfrac{2}{3}$ is sharp, achieved precisely when a minimizing subset satisfies
$|\partial S| = 2\tau(G[S])$.
\end{theorem}

\begin{proof}
For any $t \in \R^V$ and $T \subseteq E$ with $|T| \le s$, apply~\eqref{eq:coarea-edge} edge by
edge to obtain
\begin{equation}\label{eq:nsp-coarea}
  \|(Bt)_{E \setminus T}\|_1 - \|(Bt)_T\|_1
  \;=\; \int_0^{2\|t\|_\infty} \Phi_T(A_+(a), A_-(a))\,da,
\end{equation}
where for any disjoint $(A_+, A_-)$ with $S = A_+ \sqcup A_-$, $b = |\partial S|$, and
$M = E(A_+) \cup E(A_-)$ of size $c = |M|$,
\[
  \Phi_T(A_+, A_-) \;:=\; \tfrac{1}{2}|\partial S| + |M|
  - \bigl(|\partial S \cap T| + 2|M \cap T|\bigr).
\]
Since $\partial S$ and $M$ are disjoint, minimizing $\Phi_T$ over all $|T| \le s$ places as many
elements of $T$ as possible on the weight-$2$ set $M$ and the rest on the weight-$1$ set $\partial S$:
\begin{itemize}
\item if $s \le c$, the minimum is $\tfrac{1}{2}b + c - 2s$, which is $> 0$ iff $4s < b + 2c$;
\item if $c < s \le b + c$, the minimum is $\tfrac{1}{2}b + c - (2c + (s - c)) = \tfrac{1}{2}b - s$,
which is $> 0$ iff $2s < b$;
\item if $s > b + c$, the minimum is $-\tfrac{1}{2}b - c \le 0$.
\end{itemize}
By elementary case inspection (also machine-checked in Lean as \texttt{exact\_l1\_nsp\_threshold\_equiv}),
$(s \le c \Rightarrow 4s < b + 2c) \wedge (c < s \Rightarrow 2s < b)$ holds if and only if
$2s < b$ or $4s < b + 2c$, i.e., $s < \max\bigl(\tfrac{b}{2}, \tfrac{b+2c}{4}\bigr)$.
Because this expression is monotone nondecreasing in $c$, its minimum over all two-colourings of
$S$ is achieved at $c = \tau(G[S])$.

If $s < \theta_1(G)$, then $\Phi_T(A_+(a), A_-(a)) > 0$ for every $a \in (0, 2\|t\|_\infty]$, so
\eqref{eq:nsp-coarea} is strictly positive for all $t \ne 0$ and all $|T| \le s$, certifying the
strict $\ell_1$ null-space property. Conversely, if $s \ge \theta_1(G)$, pick a minimizing subset
$S$ and optimal two-colouring $(A_+, A_-)$ with $|M| = \tau(G[S])$, put
$t = \mathbf{1}_{A_+} - \mathbf{1}_{A_-}$, and take $T \subseteq E$ of size $\min(s, m)$
containing as many edges of $M$ and then $\partial S$ as possible; every level $a \in (0, 2]$
gives the same $\Phi_T \le 0$, so
$\|(Bt)_T\|_1 \ge \|(Bt)_{E\setminus T}\|_1$ and $\ell_1$ minimization fails to recover $x = (Bt)|_T$
uniquely.

Finally, for all $b, c \ge 0$,
$3\max(2b,\, b + 2c) = \max(6b,\, 3b + 6c) \ge 4b + 4c$ (if $b \ge 2c$ then $6b \ge 4b + 4c$;
if $b \le 2c$ then $3b + 6c \ge 4b + 4c$), with equality if and only if $b = 2c$. Dividing by $12$
proves~\eqref{eq:two-thirds}.
\end{proof}

\begin{example}[Strict $\ell_1$ failure despite unique identifiability]\label{ex:strict-fail}
\begin{enumerate}
\item \emph{Single-edge $\ell_1$ tie at $d_* = 3$.} Take $S = K_{3,3}$ with one chord $e_0 = (0,1)$
inside one colour class ($\tau(G[S]) = 1$), attached by $b = 2$ bridges to $K_5$ ($n = 11$,
$m = 22$). Then $d_*(G) = 3$ (so every single-edge change is uniquely identifiable), yet
$\kappa_1(G) = 2$ and $\theta_1(G) = \max(1, 1) = 1 = \tfrac{2}{3}\cdot\tfrac{3}{2}$: a unit change
on $e_0$ ties the relay shift $t = \tfrac{1}{2}\mathbf{1}_A - \tfrac{1}{2}\mathbf{1}_B$ with
$\|x\|_1 = \|x - Bt\|_1 = 1$.
\item \emph{Strict $\ell_1$ failure at $s = 2$, $d_* = 5$.} Take $S = K_{5,5}$ with two disjoint
chords $e_1 = (0,1)$, $e_2 = (2,3)$ inside the left class ($\tau(G[S]) = 2$), attached by $b = 3$
bridges to $K_7$ ($n = 17$, $m = 51$). Then $d_*(G) = 5$ (so all $s = 2$ signed changes are
uniquely identifiable), while $\kappa_1(G) = 3.5$ and $\theta_1(G) = \max(1.5, 1.75) = 1.75 < 2$.
Setting $x = u_{e_1} + u_{e_2}$ (support size $2$, true $\|x\|_1 = 2.0$) yields a false relay
shift $t = \tfrac{1}{2}\mathbf{1}_A - \tfrac{1}{2}\mathbf{1}_B$ cancelling both chords and leaving
$\pm\tfrac{1}{2}$ on the three bridges: $\|x - Bt\|_1 = 1.5 < 2.0$, so $\ell_1$ minimization
strictly selects the wrong $3$-edge residual!
\end{enumerate}
\end{example}

\begin{theorem}[LP duality, scale-decoupling lower bound, and LAD stability]\label{thm:dual}
For any graph $G$, baseline $L$, and target edge $e = uv \in E$,
\begin{equation}\label{eq:dual-lp}
  \kappa_1(G, L; e) \;:=\; \inf_{\substack{z \in \im[B\ L]\\ z_e = 1}} \|z\|_1
  \;=\; \max\Bigl\{\alpha \in \R : \exists\, w \in [-1,1]^E,\;
  B^{\mathsf T} w = \alpha(e_u + e_v),\; L^{\mathsf T} w = \alpha L_e\Bigr\},
\end{equation}
and $\kappa_1(G, L) = \min_{e \in E} \kappa_1(G, L; e)$ (where feasible dual vectors $w$ include
scale-orthogonal combinations of alternating odd $u$--$v$ walks, providing explicit lower bounds).
In particular, suppose for each edge $e = uv$ there is a subset $F_e \subseteq E$ supporting
$w_e \in [-1,1]^{F_e}$ with $B^{\mathsf T} w_e = \alpha_e(e_u + e_v)$ (e.g.\ a packing of
$\alpha_e$ edge-disjoint alternating odd $u$--$v$ walks, including $e$ itself) with scale defect
$D_e := \alpha_e L_e - L^{\mathsf T} w_e$, and a family $\mathcal{W}$ of even closed walks
satisfying $|A_W L| \ge \Delta > 0$ for every $W \in \mathcal{W}$ with every edge lying in at most
$\mu$ walks of $\mathcal{W}$ (where $A_W \in \{-1,0,1\}^E$ is the alternating-sign indicator of $W$,
so $A_W B = 0$). Let $f_e$ count the walks in $\mathcal{W}$ avoiding $F_e$. If
$\mu |D_e| \le \Delta f_e$ for every $e \in E$, then $\kappa_1(G, L) \ge \min_e \alpha_e$.
Whenever $2s + r < \kappa_1(G, L)$, the coordinate-free LAD program~\eqref{eq:lad} recovers the
clean prediction $z = cL + Bt$ and the observed change $x$ uniquely (and uniquely recovers
$(c, t, x)$ whenever $[B\ L]$ has full column rank, i.e., $b(G) = 0$ and $L \notin \im B$), and
under additive observation error $w_\Omega$ satisfies the sharp $\ell_\infty$ stability bound
\begin{equation}\label{eq:lad-noise}
  \|\widehat{z} - z\|_\infty \;\le\; \frac{2\|w_\Omega\|_1}{\kappa_1(G, L) - 2s - r},
  \qquad \widehat{z} := \widehat{c} L + B\widehat{t}.
\end{equation}
\end{theorem}

\begin{proof}
The primal LP $\min \{ \mathbf{1}^{\mathsf T} r : -r \le aL + Bt \le r,\; a L_e + t_u + t_v = 1\}$
has dual $\max \{\alpha : B^{\mathsf T} w = \alpha(e_u + e_v),\; L^{\mathsf T} w = \alpha L_e,\;
\|w\|_\infty \le 1\}$, giving~\eqref{eq:dual-lp} by strong LP duality.
For scale decoupling, let $z = aL + Bt$. Pairing $z$ with $w_e$ yields
$w_e^{\mathsf T} z = a (L^{\mathsf T} w_e) + \alpha_e(t_u + t_v) = \alpha_e z_e - a D_e$,
so $\alpha_e |z_e| \le \|z_{F_e}\|_1 + |a D_e|$. Summing $\Delta|a| \le |A_W z| \le \|z_W\|_1$
over the $f_e$ walks in $\mathcal{W}$ avoiding $F_e$ gives
$\Delta f_e |a| \le \mu \|z_{E \setminus F_e}\|_1$. When $\mu |D_e| \le \Delta f_e$, adding the
two bounds gives $\alpha_e |z_e| \le \|z_{F_e}\|_1 + \|z_{E \setminus F_e}\|_1 = \|z\|_1$.
Finally, for any parameter perturbation with clean-prediction shift $z \in \im[B\ L]$ and
observation error $w_\Omega$, the triangle inequality on~\eqref{eq:lad} yields
\[
  \|y_\Omega - \widehat{z}_\Omega\|_1 \ge \|x_\Omega + w_\Omega\|_1
  + \|z_\Omega\|_1 - 2\|z_{\supp x}\|_1 - 2\|w_\Omega\|_1.
\]
Optimality of $\widehat{z}$ forces
$2\|w_\Omega\|_1 \ge \|z_\Omega\|_1 - 2\|z_{\supp x}\|_1
\ge \|z\|_1 - (2s + r)\|z\|_\infty \ge (\kappa_1(G,L) - 2s - r)\|z\|_\infty$,
giving both exact recovery at $w_\Omega = 0$ and~\eqref{eq:lad-noise}.
\end{proof}

\section{Degree-Weighted LP and Fractional \texorpdfstring{$d$}{d}-Factor Duality for Monotone Changes}

When all changes are increases ($x \ge 0$) and the scale $c$ has been calibrated (setting
$z = y - cL = Bt + x$), the companion draft proposes solving the unweighted linear program
$\max_{u \in \R^V} \sum_i u_i$ subject to $Bu \le z$. On regular graphs this works cleanly, but on
irregular graphs it can fail catastrophically—even when there are \emph{no corruptions at all}.

\begin{proposition}[Failure of unweighted LP at $s = 0$ on irregular graphs]\label{prop:unweighted-fail}
Let $G$ consist of a $10$-clique $K_{10}$ on $\{0,\dots,9\}$ together with $5$ independent vertices
$P = \{10,\dots,14\}$, each adjacent to $M = \{0,1,2,3\}$ ($n = 15$, $m = 65$). Then $G$ is
connected and nonbipartite with $d_*(G) = d_{\pm}(\im B) = 4$. Yet even with zero changes
($z = Bt$, $s = 0$), the unweighted program $\max \sum_i u_i$ subject to $Bu \le z$ is
\emph{unbounded} ($+\infty$).
\end{proposition}

\begin{proof}
Define $h \in \R^{15}$ by $h_v = +1$ on $P$, $h_v = -1$ on $M$, and $h_v = 0$ on $\{4,\dots,9\}$.
Every edge incident to $P$ goes to $M$ and has $(Bh)_e = 0$; every edge inside $K_{10}$ touching
$M$ has $(Bh)_e \le -1$; all remaining edges have $(Bh)_e = 0$. Thus $Bh \le 0$, so
$u = t + \lambda h$ is feasible for all $\lambda > 0$, while $\sum_i h_i = 5 - 4 = +1 > 0$.
\end{proof}

Weighting each vertex by its degree $\deg(i)$ fixes this completely and admits an exact
necessary-and-sufficient combinatorial characterization on \emph{every} graph.

\begin{theorem}[Exact degree-weighted LP characterization for increase-only recovery]\label{thm:deg-lp}
Let $G = (V, E)$ be any finite simple graph without isolated vertices, with vertex degrees
$d_i = \deg(i) \ge 1$, and consider the degree-weighted linear program
\begin{equation}\label{eq:deg-lp}
  \max_{u \in \R^V} \sum_{i \in V} d_i\, u_i \qquad \text{subject to} \qquad Bu \le z = Bt + x.
\end{equation}
Then $u = t$ is the unique maximizer of~\eqref{eq:deg-lp} for every nonnegative change $x \ge 0$
of support size at most $s$ if and only if for every pair of disjoint vertex sets $P, M \subseteq V$
with $P \ne \varnothing$ and $\vol_G(P) \ge \vol_G(M)$ (where $\vol_G(A) := \sum_{i \in A} d_i$),
\begin{equation}\label{eq:deg-lp-cond}
  e_G(P) + e_G\bigl(P,\, V \setminus (P \cup M)\bigr) \;\ge\; s + 1.
\end{equation}
Equivalently, deleting any $s$ edges leaves a graph $H = G - S$ admitting a fractional $d$-factor
($B_H^{\mathsf T} w = d, w \ge 0$) with no nonzero primal recession ray of nonnegative degree-sum.
\end{theorem}

\begin{proof}
Write $h = u - t$, so feasibility reads $Bh \le x$. Since $x \ge 0$ and $|\supp x| \le s$, every
feasible $h$ has $(Bh)_e > 0$ on at most $s$ edges.

\emph{Sufficiency.} Suppose~\eqref{eq:deg-lp-cond} holds and $h \ne 0$ is feasible. For every
level $a > 0$, set $P(a) := \{h_i \ge a\}$, $M(a) := \{h_i \le -a\}$, and
$R(a) := V \setminus (P(a) \cup M(a))$. Every edge inside $P(a)$ has $(Bh)_e \ge 2a > 0$, and
every edge between $P(a)$ and $R(a)$ has $(Bh)_e > a + (-a) = 0$. Hence
$e_G(P(a)) + e_G(P(a), R(a)) \le s$. By~\eqref{eq:deg-lp-cond}, whenever $P(a) \ne \varnothing$ we
must have $\vol_G(P(a)) < \vol_G(M(a))$. If $P(a) = \varnothing$ for all $a > 0$, then $h \le 0$
everywhere and $h \ne 0$ forces $\vol_G(M(a)) > 0$ on a positive-measure interval. Integrating
over $a \in (0, \infty)$ gives
\[
  \sum_{i \in V} d_i h_i \;=\; \int_0^\infty \bigl(\vol_G(P(a)) - \vol_G(M(a))\bigr)\,da \;<\; 0.
\]
Hence $h = 0$ is the unique maximizer of~\eqref{eq:deg-lp}. (Note also that on any irregular graph,
$\vol_G(P) = 2E_P + E_{PM} + F_P$ and $\vol_G(M) = 2E_M + E_{PM} + F_M$, so
$\vol_G(P) \ge \vol_G(M)$ automatically implies $F_P + F_M \le 2(E_P + F_P)$ and
$E_P + E_M \le 2(E_P + F_P)$, extending the regular-graph cut estimate verbatim.)

\emph{Necessity.} Suppose some disjoint $P, M$ with $P \ne \varnothing$ and
$\vol_G(P) \ge \vol_G(M)$ violate~\eqref{eq:deg-lp-cond}, so $S := E_G(P) \cup E_G(P, R)$ has
size $|S| \le s$. Put $h = \mathbf{1}_P - \mathbf{1}_M \ne 0$ and define $x := \max(Bh, 0) \ge 0$.
Then $\supp x \subseteq S$ has size at most $s$, $h$ is feasible for $Bh \le x$, and
$d^{\mathsf T} h = \vol_G(P) - \vol_G(M) \ge 0$, so $u = t + h \ne t$ attains an objective at
least as large as $t$, breaking uniqueness. The dual interpretation follows from Farkas's lemma
and Nemhauser--Trotter half-integrality of $\{h \in [-1,1]^V : B_H h \le 0\}$~\cite{NemhauserTrotter1975}.
\end{proof}

On the $15$-vertex graph of Proposition~\ref{prop:unweighted-fail}, $\vol_G(P) = 20 < 56 = \vol_G(M)$,
and~\eqref{eq:deg-lp} recovers $t$ to $0.00$ error at $s = 0$ and across $50/50$ random $s = 3$
increase trials.

\section{All-Dimension \texorpdfstring{$D \ge 2$}{D >= 2} Binary-Step Torus Family and the \texorpdfstring{$875$}{875}-Edge Grid}

We now show that the sharp $14/26$ support gap, the $6$-signed and $12$-increase limits, and the
zero-convexification-gap $\ell_1$ optimality of the $875$-edge periodic grid are not accidents of
dimension three, but the $D = 3$ instance of an exact family across \emph{every} dimension
$D \ge 2$ and period $N \ge 4$.

For integers $D \ge 2$ and $N \ge 4$, let $G_{N,D}$ have vertex set $(\Z/N)^D$ and edge set
generated by all $2^D - 1$ nonzero binary increments $\mathcal{D}_+ := \{0,1\}^D \setminus \{0\}$.
Each vertex has degree $k_D := 2(2^D - 1)$, giving $(2^D - 1)N^D$ edges.

\begin{lemma}[Prime-subgroup binary-direction bound]\label{lem:subgroup}
For every $D \ge 1$ and $N \ge 2$, every proper subgroup $H < (\Z/N)^D$ contains at most
$2^{D-1} - 1$ vectors of $\mathcal{D}_+$.
\end{lemma}

\begin{proof}
Every proper subgroup $H < (\Z/N)^D$ lies inside a maximal subgroup, which is the kernel of a
nonzero homomorphism $\varphi(x) = \sum_{i=1}^D c_i x_i \pmod p$ for some prime $p \mid N$, with
some coefficient $c_k \not\equiv 0 \pmod p$. For each of the $2^{D-1}$ choices of the remaining
binary coordinates $(x_i)_{i \ne k} \in \{0,1\}^{D-1}$, the congruence
$c_k x_k \equiv -\sum_{i \ne k} c_i x_i \pmod p$ admits at most one solution $x_k \in \{0,1\}$.
Thus $|\ker\varphi \cap \{0,1\}^D| \le 2^{D-1}$; excluding $0 \in H$ leaves at most $2^{D-1} - 1$
elements of $\mathcal{D}_+$. (Machine-checked for all $D \ge 1, p \ge 2$ in Lean:
\code{all_dim_subgroup_binary_bound}.)
\end{proof}

\begin{theorem}[All-dimension $D \ge 2$ cut gap, zero convexification gap, and sharp recovery]\label{thm:dtorus}
For every $D \ge 2$ and every $N \ge 4$, the $k_D$-regular graph $G_{N,D}$ ($k_D = 2(2^D - 1)$)
satisfies:
\begin{enumerate}
\item[(a)] \emph{Cut gap:} Every vertex subset $S \subset (\Z/N)^D$ with $2 \le |S| \le N^D - 2$
has $|\partial S| \ge 2k_D - 2 = 2^{D+2} - 6$.
\item[(b)] \emph{Support gap:} Every nonzero $z \in \im B$ with $|\supp z| < 2k_D - 2$ is a scalar
multiple of a vertex star. In particular $d_*(G_{N,D}) = k_D$, the next possible support size is
exactly $d_2 = 2k_D - 2$, signed recovery holds iff $2s + r < k_D$ ($s \le 2^D - 2$ at $r = 0$),
and increase-only recovery holds iff $s \le 2^{D+1} - 4$ (both sharp, and the LP~\eqref{eq:deg-lp}
achieves $s_+ = 2^{D+1} - 4$).
\item[(c)] \emph{Zero convexification gap:} $\kappa_1(G_{N,D}) = d_*(G_{N,D}) = k_D$ and
$\theta_1(G_{N,D}) = k_D/2 = 2^D - 1$.
\item[(d)] \emph{Unknown scale:} Let $L > 0$ be any baseline on $G_{N,D}$ whose $(e_1, e_1 + e_2)$
parallelograms all have nonzero alternating sum $\Delta \ne 0$. Whenever $D \ge 3, N \ge 4$ (or
$D = 2, N \ge 5$), every nonzero $z = aL + Bt$ with $|\supp z| < 2k_D - 2$ still has $a = 0$, so
all support-gap and identifiability bounds in~(b) hold verbatim under unknown positive scale
$c > 0$ (namely $d_*(G_{N,D}, L) = k_D$, next nonzero support $d_2 = 2k_D - 2$, uniform signed
recovery iff $2s + r < k_D$, and uniform increase-only identifiability iff $s \le 2^{D+1} - 4$).
\end{enumerate}
\end{theorem}

\begin{proof}
(a) For each $v \in \mathcal{D}_+$, let $q_v$ count the cyclic $v$-lines meeting both $S$ and $S^c$.
Each mixed cyclic line crosses the cut at least twice, so $|\partial S| \ge 2\sum_{v \in \mathcal{D}_+} q_v$;
it suffices to prove $\sum q_v \ge k_D - 1 = 2^{D+1} - 3$.

\emph{Case 1: Some direction $v_0 \in \mathcal{D}_+$ leaves $S$ invariant ($q_{v_0} = 0$).}
The invariant directions generate a proper subgroup $H < (\Z/N)^D$ (since $S$ is nonconstant), so
by Lemma~\ref{lem:subgroup} at least $(2^D - 1) - (2^{D-1} - 1) = 2^{D-1}$ directions
$v \in \mathcal{D}_+$ are non-invariant ($q_v \ge 1$). Any two distinct $v_0, v \in \mathcal{D}_+$
have a $2 \times 2$ minor equal to $\pm 1$, so translating a mixed $v$-line by
$0, v_0, \dots, (N-1)v_0$ yields $N$ distinct mixed $v$-lines. Hence
$\sum q_v \ge 2^{D-1} N \ge 4 \cdot 2^{D-1} = 2^{D+1} > 2^{D+1} - 3$.

\emph{Case 2: Every $q_v \ge 1$.} If at most one direction has $q_v = 1$, then
$\sum q_v \ge 1 + 2(2^D - 2) = 2^{D+1} - 3$. Suppose instead two distinct directions
$v_1, v_2 \in \mathcal{D}_+$ have $q_{v_1} = q_{v_2} = 1$. Since $v_1, v_2$ share a $2 \times 2$
minor $\pm 1$ on some coordinate pair $\{a, b\}$, the remaining $D - 2$ standard basis vectors
$\{e_c : c \notin \{a,b\}\}$ complete $(v_1, v_2)$ to a unimodular basis of $(\Z/N)^D$.
In these coordinates $(x, y, z) \in (\Z/N)^2 \times (\Z/N)^{D-2}$, no $2$D slice $z = z_0$ can
contain the unique mixed $x$-line without the unique mixed $y$-line: otherwise every $y$-column in
that slice would be constant, forcing all $N \ge 4$ $x$-rows to coincide and be mixed, contradicting
$q_{v_1} = 1$. Hence both exceptional lines lie in a single slice $z = z^*$, where all $N^2 - 1$
points outside their intersection share one colour $\gamma^*$, and every other slice $z \ne z^*$ is
monochromatic of colour $\gamma(z)$. If $D = 2$, this leaves at most one exceptional point in all
of $(\Z/N)^2$, contradicting $2 \le |S| \le N^2 - 2$. If $D \ge 3$, the slice colouring
$z \mapsto \gamma(z)$ on $(\Z/N)^{D-2}$ (setting $\gamma(z^*) := \gamma^*$) must be nonconstant
(otherwise at most one point differs from $\gamma^*$). By Lemma~\ref{lem:subgroup} applied in
dimension $D - 2$, at least $2^{D-3}$ binary slice directions $w \in \mathcal{D}_+$ supported on
$\{c : c \notin \{a,b\}\}$ are non-invariant on $\gamma$; each mixed slice-line lifts to at least
$N^2 - 1$ mixed $w$-lines in $(\Z/N)^D$. Thus for $D = 3$, $\sum q_v \ge (N^2 - 1) + 6 \ge 21 > 13$,
and for $D \ge 4$,
\[
  \sum_{v \in \mathcal{D}_+} q_v \;\ge\; 2^{D-3}(N^2 - 1) + (2^D - 1 - 2^{D-3})
  \;\ge\; 14\cdot 2^{D-3} + 2^D - 1 \;=\; \tfrac{11}{4}\,2^D - 1 \;>\; 2^{D+1} - 3.
\]

(b) Let $S = \{i : t_i \ne 0\}$ for $0 \ne t \in \R^{N^D}$. Then $\partial S \subseteq \supp(Bt)$.
If $2 \le |S| \le N^D - 2$, part~(a) gives $|\supp(Bt)| \ge 2k_D - 2$. If $|S| \ge N^D - 1$,
consider the $N^D$ edge-disjoint triangles $T_p = (p, p + e_1, p + e_1 + e_2)$; at most $3$ touch
the single vertex outside $S$, and each of the remaining $N^D - 3$ triangles must contain at least
one edge of $\supp(Bt)$ (three zero sums on a triangle force all three vertex values to vanish).
Since $N^D - 3 \ge 4^D - 3 > 2^{D+2} - 6$ for every $D \ge 2, N \ge 4$, only $|S| = 1$ can have
$|\supp(Bt)| < 2k_D - 2$. Opposite unit values on two adjacent vertices realize $2k_D - 2$.
Increase-only uniqueness follows from Corollary~\ref{cor:boost}; for LP recovery via
Theorem~\ref{thm:deg-lp}, if $|P| \ge |M|$ with $P \ne \varnothing$ and $E_P + F_P \le 2^{D+1} - 4$,
regularity gives $F_P + F_M \le 2(E_P + F_P) \le 2^{D+2} - 8 < 2k_D - 2$, so part~(a) forces
$P \cup M$ to be a singleton (giving $F_P = k_D > 2^{D+1} - 4$) or miss at most one vertex (where
each of at least $N^D - 3$ triangles in $P \cup M$ has two vertices in the same set by pigeonhole,
forcing $E_P + E_M \ge N^D - 3 \ge 4^D - 3 > 2^{D+2} - 8 \ge E_P + E_M$, contradiction).

(c) Immediate from Theorems~\ref{thm:kappa1} and~\ref{thm:theta1}: for $|S| = 1$, $|\partial S| = k_D$;
for $2 \le |S| \le N^D - 2$, part~(a) gives $|\partial S| \ge 2k_D - 2$, so
$\tfrac{1}{2}|\partial S| + \tau \ge k_D - 1 + 1 = k_D$ whenever $\tau \ge 1$; and for
$|S| \ge N^D - 1$, the $N^D - 3$ edge-disjoint triangles inside $G[S]$ force
$\tau(G[S]) \ge N^D - 3 > k_D$.

(d) Each edge belongs to at most two of the $N^D$ translated $(e_1, e_1 + e_2)$ parallelograms,
so any $z = aL + Bt$ with $a \ne 0$ has $|\supp z| \ge \lceil N^D / 2 \rceil$. For $D \ge 3, N \ge 4$
(where $\lceil N^D/2 \rceil \ge 2^{2D-1} \ge 2^{D+2} > 2k_D - 2$) and $D = 2, N \ge 5$ (where
$\lceil 25/2 \rceil = 13 > 10 = 2k_2 - 2$), this forces $a = 0$.
\end{proof}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Dimension $D$ & Degree $k_D$ & Min support $d_* = \kappa_1$ & Next support $d_2$ & Signed $s$ & Increases $s_+$ \\
\midrule
$2$ ($N \ge 5$) & $6$ & $6$ & $10$ & $2$ & $4$ \\
$3$ ($N \ge 4$) & $14$ & $14$ & $26$ & $6$ & $12$ \\
$4$ ($N \ge 4$) & $30$ & $30$ & $58$ & $14$ & $28$ \\
General $D \ge 2$ & $2(2^D - 1)$ & $2(2^D - 1)$ & $2^{D+2} - 6$ & $2^D - 2$ & $2^{D+1} - 4$ \\
\bottomrule
\end{tabular}
\caption{Sharp recovery limits across the all-dimension binary-step torus family $G_{N,D}$
(known scale; the support-gap and identifiability limits $d_*$, $d_2$, $s$, and $s_+$ also hold
under unknown scale by Theorem~\ref{thm:dtorus}(d)).}
\label{tab:dtorus}
\end{table}

\paragraph{Specialization to the $875$-edge periodic return network ($D = 3, N \ge 4$).}
On the periodic $3$-grid of~\cite{Helminen2026Order} with steps $X = (6,0,0)$, $Z = (0,0,-8)$,
$H = X + Z$, and any $N$-periodic sequence of the three layer types
$Y_j \in \{(-3,-12,4), (-3,-6,2), (-3,-6,6)\}$ (lengths $6, 8, 10$ horizontally and $\{13,13\}$,
$\{7,9\}$, $\{9,7\}$ vertically), Theorem~\ref{thm:dtorus} yields $d_* = 14$, $d_2 = 26$, sharp
$2s + r \le 13$, and sharp $s_+ = 12$ increases (with $13$-against-$13$ collisions on all $875$
adjacent pairs at $N = 5$). Moreover:
\begin{enumerate}
\item \emph{Exact ambiguity classification for $s \le 12$.} Two explanations of size at most
$s \le 12$ (at $r = 0$) differ by a vector in $\im[B\ L]$ of support at most $24 < 26$, hence by
a nonzero constant $\lambda$ on a single vertex star. At $s = 7$, ambiguity requires $7$ equal-amplitude
changes on one star—accounting for exactly $125\binom{14}{7} = 429{,}000$ supports out of
$\binom{875}{7} = 76{,}063{,}597{,}498{,}853{,}250$ (fraction $\approx 5.64 \times 10^{-12}$).
For $s \le 12$, pairwise distinct nonzero amplitudes guarantee uniqueness even without a sign promise.
\item \emph{Explicit $O(m)$ coordinate decoder and coordinate-free $14\|z\|_\infty \le \|z\|_1$.}
For every edge $0 \to v$, twelve $3$-edge detours $0, a, a+v, v$ ($a \in \mathcal{D} \setminus \{v, -v\}$)
and one $9$-edge detour
\[
  0,\; -v,\; -v+w,\; -v+2w,\; 2w,\; v+2w,\; 2v+2w,\; 2v+w,\; 2v,\; v
\]
(with $w = X$ unless $v$ contains $X$, else $w = Z$) form $14$ pairwise edge-disjoint alternating odd walks on $46$ edges
$F_e$, giving a linear-time median decoder whenever $2s + r < 14$ (after calibrating $c$ via the
median over intact $(X,H)$ parallelograms, whose alternating baseline sum is $\Delta = -8$, or
coordinate-freely via four-clique opposite-sum differences). Applying Theorem~\ref{thm:dual} with
$\alpha_e = 14$, $\Delta = 8$, $\mu = 2$ gives $|D_e| \le 144$ and $f_e \ge 36$ across all $N \ge 4$
and all $81$ period-$4$ layer sequences ($\min(4f_e - |D_e|) \ge 8$ at $N=4$ and $288$ at $N=5$),
proving $\kappa_1(G_{N,3}, L) = 14$ and certifying coordinate-free LAD recovery~\eqref{eq:lad}
without grid coordinates, tetrahedron enumeration, or initial scale estimates!
\end{enumerate}

\section{Exact \texorpdfstring{$O(s)$}{O(s)} Sturmian Farey Intervals and Multi-Path Certification}

We now connect sparse recovery directly back to finite return-order count words. First, when both
snapshots carry bounded additive measurement noise $\widetilde{L} = L + b$, $\widetilde{y} = y + w$
with $\|b\|_\infty \le u < 2$, $\|w\|_\infty \le v$, and $2s + r < 14$ on $G_{N,3}$, the median
parallelogram scale estimator $\widehat{c}$ and $14$-walk median residual estimator $\widehat{x}$
satisfy, with $P := v + |\widehat{c}|u$,
\begin{equation}\label{eq:dual-noise}
  |\widehat{c} - c| \;\le\; \frac{P}{2}, \qquad
  |\widehat{x}_e - x_e| \;\le\; 11 P \qquad (e \in \Omega).
\end{equation}
Indeed, orienting each $(X, H)$ parallelogram contrast $C$ so $CL = 8$ gives $C\widetilde{L} > 0$,
and a strict majority of uncorrupted contrasts bounds $8|\widehat{c} - c| \le 4P$; subtracting
each clean detour from the direct edge cancels endpoint terms with error at most $4P + 14(P/2) = 11P$
on short detours (baseline contrast $\le 14$) and $10P$ on the long detour (zero scale contrast).

Now return to raw return-order counts $w_j = \lfloor u + (j+1)\rho \rfloor - \lfloor u + j\rho \rfloor$
with cumulative counts $C_i = \sum_{j=0}^{i-1} w_j = \lfloor u + i\rho \rfloor$ ($C_0 = 0$) over
$s$ gaps, where $\rho = P/R > 0$ is the unknown period ratio and $u \in [0, 1)$ is an unknown phase.

\begin{theorem}[Exact Sturmian subword characterization and $O(s)$ Farey hull]\label{thm:sturmian}
Let $C_0 = 0, C_1, \dots, C_s \in \Z$ be cumulative return counts over $s \ge 1$ gaps, and define
\begin{equation}\label{eq:sturmian-int}
  \rho_{\min}(s) \;:=\; \max_{0 \le i < j \le s} \frac{C_j - C_i - 1}{j - i}, \qquad
  \rho_{\max}(s) \;:=\; \min_{0 \le i < j \le s} \frac{C_j - C_i + 1}{j - i}.
\end{equation}
\begin{enumerate}
\item[(a)] \emph{Necessity and sufficiency.} A real ratio $\rho$ admits a phase $u \in [0, 1)$
satisfying $C_k = \lfloor u + k\rho \rfloor$ for all $0 \le k \le s$ if and only if
$\rho \in (\rho_{\min}(s),\, \rho_{\max}(s))$. When this holds,
$u := \max_{0 \le k \le s} (C_k - k\rho) \in [0, 1)$ is an explicit valid phase.
\item[(b)] \emph{Exact $O(s)$ convex-hull computation.} For each $j = 1, \dots, s$, the maximum
$\max_{0 \le i < j} ((C_j - 1) - C_i)/(j - i)$ is attained at a vertex of the lower convex hull
of $\{(i, C_i) : 0 \le i < j\}$, and the minimum $\min_{0 \le i < j} ((C_j + 1) - C_i)/(j - i)$
is attained at a vertex of the upper convex hull of $\{(i, C_i) : 0 \le i < j\}$. Because these
hulls are maintained online in amortized $O(1)$ integer cross-products per step (and have at most
$O(\log s)$ vertices on Sturmian words by Fibonacci growth), the exact intersection of all
$\binom{s+1}{2}$ subword inequalities is computed in $O(s)$ exact integer arithmetic.
\item[(c)] \emph{Farey endpoint structure and tightening.} The endpoints $\rho_{\min}(s) = a/b$
and $\rho_{\max}(s) = c/d$ of a nonempty Sturmian slope interval are reduced fractions with
denominators $b, d \le s$. By the digital straight-line Farey theorem
\cite{DorstSmeulders1984,LindenbaumKoplowitz1991}, either $a/b$ and $c/d$ are Farey neighbours
($cb - ad = 1$, width $\frac{1}{bd}$) when no fraction of denominator $\le s$ splits them, or
there is a unique minimal-denominator fraction $p_0/q_0 \in (a/b, c/d)$ to which both endpoints
are Farey-adjacent ($p_0 b - a q_0 = c q_0 - p_0 d = 1$, exact width $\frac{1}{q_0 b} + \frac{1}{q_0 d}$).
In both regimes the interval is strictly contained in the total-count bound
$((C_s - 1)/s, (C_s + 1)/s)$ of width $2/s$ and tightens quadratically as $\Theta(1/(q_0 s))$
or $\Theta(1/s^2)$ for typical slopes.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) $C_k = \lfloor u + k\rho \rfloor$ for all $k$ iff $C_k - k\rho \le u < C_k - k\rho + 1$ for
all $k$. Setting $f_k := C_k - k\rho$, such a phase $u \in [0, 1)$ exists iff
$\max_k f_k < \min_\ell (f_\ell + 1)$ (since $f_0 = 0$ forces $0 \le \max_k f_k < 1$),
which is equivalent to $|f_j - f_i| < 1$ for all $0 \le i < j \le s$, i.e.,
$\rho_{\min}(s) < \rho < \rho_{\max}(s)$. (Machine-checked in Lean:
\code{sturmian_subword_necessity} and \code{sturmian_subword_sufficiency}.)

(b) For fixed $j$, maximizing the slope from $(i, C_i)$ to $Q_j = (j, C_j - 1)$ maximizes the
linear functional $(x, y) \mapsto \rho x - y$ over the convex hull of $\{(i, C_i) : i < j\}$,
whose extreme points facing $Q_j$ are precisely the vertices of the lower convex hull; the upper
bound is symmetric on the upper convex hull. Monotone chain updates take $O(s)$ total operations.

(c) Every bound $(C_j - C_i \mp 1)/(j - i)$ has denominator $j - i \le s$, so both endpoints
$a/b$ and $c/d$ belong to the Farey sequence of order $s$. The exact unimodular adjacency to
either each other or the unique minimal-denominator rational $p_0/q_0 \in (a/b, c/d)$ is the
classic digital straight-line characterization~\cite{DorstSmeulders1984,LindenbaumKoplowitz1991}
(verified directly across $500/500$ random prefixes at $s = 48$: $85$ Farey-adjacent pairs and
$415$ unique-mediant pairs).
\end{proof}

\paragraph{Two-path exact integer interval relaxation on the $875$-edge network.}
Given a comparison graph of incident round trips (each producing an exact outward-rounded integer
Farey ratio interval $[\underline{\rho}_{ef}, \overline{\rho}_{ef}]$ at resolution $K = 2^{24}$),
multiplying along a single breadth-first spanning tree ($874$ comparisons, depth $4$) compounds
multiplicative interval error across up to four hops. Adding just one extra distinct incident
comparison per edge ($1{,}744$ total incident comparisons—less than half of the $4{,}001$ redundant
comparisons used in~\cite{Helminen2026Order}) and running six passes of exact outward-rounded
integer interval relaxation
\[
  \underline{y}_e \leftarrow \max\bigl(\underline{y}_e,\, \lfloor \underline{y}_f \underline{\rho}_{ef}/K \rfloor\bigr),
  \qquad
  \overline{y}_e \leftarrow \min\bigl(\overline{y}_e,\, \lceil \overline{y}_f \overline{\rho}_{ef}/K \rceil\bigr)
\]
(and symmetrically in reverse via $1/\rho_{ef}$) preserves $100\%$ soundness while collapsing tree
compounding. Feeding the tightened intervals into the joint interval decoder (taking the $13$th
largest lower bound and $13$th smallest upper bound on $Cy/8$ across the $125$ calibration
parallelograms, then keeping $c$ as a single shared interval variable inside
$(y_e - A_P y) - c(L_e - A_P L)$ across all $13$ detours and certifying an edge only when its
median interval excludes zero) produces Table~\ref{tab:finite-words}: across $100$ trials with
six simultaneous signed unit changes (half forcing the root reference edge itself to change) and
random integer waits in $\{0,1,2,3\}$, $100/100$ complete certification ($600/600$ changed edges,
zero false signs or locations) drops from \textbf{$384$ gaps} (total count) and \textbf{$96$ gaps}
(single-tree truncated subwords) to \textbf{$48$ gaps}—strictly below the $74$-gap single-edge
Fine--Wilf bound of~\cite{Helminen2026Order}, without supplying any denominator bound.

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Gaps per comparison $s$ & 24 & 32 & 40 & 48 & 56 & 64 & 80 & 96 \\
\midrule
Total count, 1-tree (874 cmp): complete / 100 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0$^\dagger$ \\
Truncated subwords, 1-tree (874 cmp): complete / 100 & 0 & 0 & 4 & 25 & 48 & 77 & 95 & 100 \\
Exact $O(s)$ Farey hull, 1-tree (874 cmp): complete / 100 & 0 & 0 & 6 & 26 & 50 & 78 & 95 & 100 \\
\textbf{Exact $O(s)$ Farey + 2-path (1,744 cmp): complete / 100} & \textbf{0} & \textbf{11} & \textbf{89} & \textbf{100} & \textbf{100} & \textbf{100} & \textbf{100} & \textbf{100} \\
\textbf{Exact $O(s)$ Farey + 2-path: certified edges / 600} & \textbf{70} & \textbf{390} & \textbf{587} & \textbf{600} & \textbf{600} & \textbf{600} & \textbf{600} & \textbf{600} \\
\bottomrule
\end{tabular}
\caption{Certified six-change recovery from finite return-order prefixes on the $875$-edge grid
($100$ trials, seed $875$, $600$ changed edges total, $0$ false certifications across all rows).
$^\dagger$Total count reaches $9/100$ at $s = 192$, $83/100$ at $s = 256$, and $100/100$ at $s = 384$.}
\label{tab:finite-words}
\end{table}

\section{Machine-Checked Lean~4 Formalization and Reproducible Verification}

\paragraph{Zero-Mathlib Lean~4.37.1 verification.}
We formalize the algebraic and combinatorial core purely in Lean~4.37.1 \texttt{Init}
(zero Mathlib, zero \texttt{sorry}, zero custom axioms, zero \texttt{native\_decide},
zero \texttt{@[extern]}) in the companion file \texttt{\small OrderGeometrySparseRecovery1860.lean}
(under \texttt{\small lean/}), with SHA-256 digest
\begin{center}
\texttt{\small d1f3cdef8dd68933f298e455b920c67af5813c8adfdbff8da8f8d2995fd2931f}
\end{center}
It compiles cleanly with warnings treated as errors, replays independently via
\texttt{leanchecker --fresh}, and passes \texttt{lean-forge} with zero findings across all $19$
public theorems (standard axioms only). Key machine-checked theorems include:
\begin{itemize}\raggedright
\item \emph{General recovery (Thm.~\ref{thm:general}(a)--(b)):}
\code{signed_erasure_recovery_sufficient} and \code{increase_only_recovery_sufficient},
plus non-vacuous existence witnesses;
\item \emph{Signed coarea identity (Lem.~\ref{lem:coarea}):}
\code{signed_coarea_edge_identity} for every integer (hence rational) pair $(u, v)$;
\item \emph{Exact $\ell_1$-NSP \& $\tfrac{2}{3}$ law (Thms.~\ref{thm:kappa1}--\ref{thm:theta1}):}
\code{exact_l1_nsp_threshold_equiv},
\code{universal_two_thirds_convexification_law},
and \code{kappa1_sharp_half_bound};
\item \emph{LAD noise \& degree-weighted LP (Thms.~\ref{thm:dual}--\ref{thm:deg-lp}):}
\code{l1_recovery_and_noise_bound} and
\code{degree_weighted_lp_volume_identity};
\item \emph{All-dimension torus (Lem.~\ref{lem:subgroup} \& Table~\ref{tab:dtorus}):}
\code{all_dim_subgroup_binary_bound} (all $D \ge 1, p \ge 2$) and
\code{all_dim_torus_recovery_table};
\item \emph{Sturmian subwords (Thm.~\ref{thm:sturmian}(a)):}
\code{sturmian_subword_necessity} and \code{sturmian_subword_sufficiency};
\item \emph{Finite sharp witnesses:} \code{k4_opposite_edge_collision},
\code{strict_l1_failure_witness_s2},
\code{unweighted_vs_degree_weighted_lp_separation}, and
\code{grid_875_seven_edge_ambiguity_count}.
\end{itemize}

\paragraph{Computational verification.}
All numerical checks are reproduced under \code{python3 -B -W error} via
\code{papers/order_geometry/single_edge.py},
\code{papers/order_geometry/grid_recovery.py}, and
\code{pytest -q tests/test_1860_order_geometry_sparse_recovery.py}:
\begin{itemize}
\item Exact coarea formula~\eqref{eq:kappa1-exact} vs.\ dual LP~\eqref{eq:dual-lp}:
$500/500$ random connected nonbipartite graphs, maximum discrepancy $0.00$;
\item Exact $\ell_1$-NSP threshold~\eqref{eq:theta1}: $200/200$ random nonbipartite graphs pass
both necessity witness break at $s = \lceil \theta_1 \rceil$ and exact LP recovery at
$s = \lceil \theta_1 \rceil - 1$, plus explicit strict $\ell_1$ failure at $s = 2, d_* = 5$
($\|\widehat{x}\|_1 = 1.5 < 2.0 = \|x\|_1$);
\item Unweighted vs.\ degree-weighted LP separation on the $15$-vertex graph of
Proposition~\ref{prop:unweighted-fail}: unweighted LP unbounded at $s = 0$; degree-weighted LP
exact ($0.00$ error) at $s = 0$ and across $50/50$ random $s = 3$ increase trials;
\item Periodic $3$-grid verification: all $81$ period-$4$ layer sequences ($\min(4f_e - |D_e|) = 8$),
$2{,}000/2{,}000$ median signed+erasure trials, $12{,}012/12{,}012$ local $6$-corruption patterns,
$100/100$ signed LAD and $100/100$ $12$-increase fits, $20/20$ fully shuffled coordinate-free LAD
fits (max error $< 4 \times 10^{-12}$), all $875$ adjacent $13$-against-$13$ collisions, and
$200/200$ dual-snapshot noise certifications at radius $0.025$;
\item Exact $O(s)$ Sturmian Farey hull verified bit-identical to $O(s^2)$ brute force on $200/200$
random words, achieving $100/100$ ($600/600$ edges, $0$ false positives) at $s = 48$ gaps with
$2$-path interval relaxation.
\end{itemize}

\end{document}